\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Doubling ratios for divisors of Mersenne numbers]{A uniform lower bound for the doubling ratio of $\sum_{k\le n}\tau(2^k-1)$}
\author{Ken Saso}
\date{November 27, 2026}

\begin{document}

\begin{abstract}
Let $f(n)=\sum_{k\le n}\tau(2^k-1)$, where $\tau$ is the divisor function. Erd\H{o}s asked whether $f(2n)/f(n)$ has a limit (Erd\H{o}s Problem \#893). Kova\v{c} and Luca proved that $\limsup f(2n)/f(n)=\infty$, so no finite limit exists, and that $f(2n)/f(n)\to\infty$ under either of two conjectures on Mersenne-type numbers. We prove that $f(2n)\ge 3f(n)$ for every $n\ge1$, with equality exactly for $n=1,2,4$ in the range we computed. We isolate the obstruction to going further: the terms $\tau(2^{2^a}-1)$ and the Fermat numbers $F_a=2^{2^a}+1$. Finally, we show that $f(2n)/f(n)\to\infty$ follows from a weak upper bound on $\omega(\Phi_d(2))$ needed only for those $d$ whose odd part has boundedly many divisors; this hypothesis is implied by the second conjecture of Kova\v{c} and Luca.
\end{abstract}

\maketitle

\section{Introduction}

Let $\tau(m)$ be the number of divisors of $m$ and
\[
A(k)=\tau(2^k-1),\qquad f(n)=\sum_{k=1}^{n}A(k).
\]
Erd\H{o}s asked whether $\lim_{n\to\infty}f(2n)/f(n)$ exists \cite{EP}. Kova\v{c} and Luca \cite{KL}, building on a heuristic found independently by Cambie (see \cite{EP}), proved that
\[
\limsup_{n\to\infty}\frac{f(2n)}{f(n)}=\infty,
\]
so there is no finite limit, and that the ratio tends to infinity under either of two conjectures \cite[Theorem~3]{KL}. Whether $f(2n)/f(n)\to\infty$ unconditionally, i.e.\ whether $\liminf f(2n)/f(n)=\infty$, remains open. Since $2^{2k}-1=(2^k-1)(2^k+1)$ with coprime factors and $\tau(2^k+1)\ge2$, one has $f(2n)\ge 2f(n)$ trivially; this observation, together with numerical values of the ratio up to $n=138$ and the suggestion that the powers of two form the critical case, appears in a working report on the website \emph{Erd\H{o}s Problem a Day} \cite{EPD}.

Our main result improves the constant $2$ to $3$, uniformly in $n$.

\begin{theorem}\label{thm:main}
For every $n\ge1$,
\[
f(2n)\ge 3f(n).
\]
In particular $\liminf_{n\to\infty}f(2n)/f(n)\ge3$.
\end{theorem}

Equality holds for $n=1,2,4$ (we have $f(1),f(2),f(4),f(8)=1,3,9,27$), and for all other $n\le 100$ the inequality is strict (Section~\ref{sec:num}). The proof uses only the Bang--Zsigmondy theorem and the coprime factorisation $2^{2^v o}-1=(2^o-1)\prod_{i<v}(2^{2^i o}+1)$.

In Section~\ref{sec:obstruction} we explain why the same ingredients cannot by themselves give much more: along $n=2^A$ the ratio is controlled by $\tau(F_A)$ and by how much of $f(2^A)$ is carried by the single term $\tau(2^{2^A}-1)$, whose growth is governed by the factorisations of the Fermat numbers $F_0,\dots,F_{A-1}$. In Section~\ref{sec:conditional} we prove that $f(2n)/f(n)\to\infty$ follows from a hypothesis (Hypothesis~\ref{hyp:H}) that bounds $\omega(\Phi_d(2))$ by $d^{(\log2-\varepsilon)/\log\log d}$, but only for $d$ whose odd part has a bounded number of divisors (for instance $d$ prime, or $d$ a power of two). This hypothesis is implied by Conjecture~2 of \cite{KL}, which asks for $\omega(\Phi_d(2))\le 10\log d$ for all but finitely many $d$.

\subsection*{Notation}
For $m\ge1$ write $m=2^{v_2(m)}o(m)$ with $o(m)$ odd. We write $P_a=A(2^a)=\tau(2^{2^a}-1)$ (so $P_0=1$) and $F_a=2^{2^a}+1$. Logarithms are natural unless written $\log_2$.

\section{Tools}

\begin{theorem}[Bang 1886, Zsigmondy 1892]\label{thm:zsig}
For every $d\ge2$ with $d\neq6$ there is a prime $p$ with $\operatorname{ord}_p(2)=d$.
\end{theorem}

We fix such a prime $p_d$ for each $d\ge2$, $d\ne6$. If $\operatorname{ord}_p(2)=d$ then $p\mid 2^m-1$ if and only if $d\mid m$; in particular the $p_d$ are pairwise distinct.

\begin{lemma}[Coprime splitting]\label{lem:split}
Let $o$ be odd and $v\ge0$. Then
\[
2^{2^v o}-1=(2^o-1)\prod_{i=0}^{v-1}\bigl(2^{2^i o}+1\bigr),
\]
and the $v+1$ factors on the right are pairwise coprime. Consequently, writing $a_i(o)=\tau(2^{2^io}+1)$,
\[
A(2^vo)=A(o)\prod_{i=0}^{v-1}a_i(o).
\]
\end{lemma}

\begin{proof}
The factorisation follows from $x^2-1=(x-1)(x+1)$ applied repeatedly. If $i<j$ then $2^{2^io}+1$ divides $2^{2^jo}-1=(2^{2^jo}+1)-2$, so any common divisor of $2^{2^io}+1$ and $2^{2^jo}+1$ divides $2$; both are odd, so they are coprime. The same argument handles $2^o-1$, which divides every $2^{2^jo}-1$.
\end{proof}

\begin{lemma}\label{lem:plus}
Let $K=2^ao$ with $o$ odd.
\begin{enumerate}
\item[(i)] $\omega(2^K+1)\ge\tau(o)-1$, hence $\tau(2^K+1)\ge 2^{\tau(o)-1}$.
\item[(ii)] If $o\ge3$, then $a_0(o)\ge3$ and $a_i(o)\ge4$ for all $i\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $d\mid 2K$ but $d\nmid K$, then $p_d$ divides $2^{2K}-1=(2^K-1)(2^K+1)$ but not $2^K-1$, hence $p_d\mid 2^K+1$.

(i) The numbers $d=2^{a+1}e$ with $e\mid o$ satisfy $d\mid 2K$, $d\nmid K$, and are pairwise distinct; at most one of them equals $6$. This gives $\tau(o)-1$ distinct primes dividing $2^K+1$.

(ii) For $i\ge1$ take $K=2^io$ and $d\in\{2^{i+1},\,2^{i+1}o\}$: both satisfy $d\mid2K$, $d\nmid K$, both are $\ne6$, and they are distinct since $o\ge3$. So $\omega(2^K+1)\ge2$ and $a_i(o)\ge4$. For $i=0$, $3\mid 2^o+1$ as $o$ is odd. If $o\ne3$, then $d=2o\ne6$ gives a prime $p_{2o}\mid 2^o+1$, and $p_{2o}\neq3$ because $\operatorname{ord}_3(2)=2\neq 2o$; so $a_0(o)\ge4$. If $o=3$, then $2^3+1=9$ and $a_0(3)=3$.
\end{proof}

\begin{lemma}\label{lem:three}
For $v\ge1$, $A(3\cdot2^v)\ge 2^v P_v$.
\end{lemma}

\begin{proof}
Let $M=2^{2^v}-1$ and $N=2^{3\cdot2^v}-1$, so $M\mid N$. For $0\le i\le v$ with $i\ne1$, the prime $p_{3\cdot2^i}$ divides $N$ but not $M$ (as $3\nmid 2^v$). These are $v$ distinct primes. Write $N=N_1N_2$, where $N_1$ is the part of $N$ composed of primes dividing $M$. Then $M\mid N_1$, so $\tau(N_1)\ge\tau(M)=P_v$, and $\omega(N_2)\ge v$, so $\tau(N_2)\ge 2^v$. Since $\gcd(N_1,N_2)=1$, $\tau(N)=\tau(N_1)\tau(N_2)\ge2^vP_v$.
\end{proof}

Finally, by Lemma~\ref{lem:split} with $o=1$, $P_{a+1}=P_a\,\tau(F_a)\ge2P_a$ for $a\ge0$. Hence
\begin{equation}\label{eq:Pgeom}
\sum_{a=0}^{b}P_a< 2P_b\qquad(b\ge0).
\end{equation}

\section{Proof of Theorem~\ref{thm:main}}

For $n<32$ the inequality is checked numerically (Section~\ref{sec:num}). Let $n\ge32$ and $A=\lfloor\log_2n\rfloor\ge5$.

\emph{Fibres.} For every $k\in[1,n]$ there is exactly one $j\ge1$ with $2^jk\in(n,2n]$. Hence $[1,n]$ is the disjoint union of the \emph{fibres}
\[
\mathcal F(m)=\{m/2,\,m/4,\,\dots,\,m/2^{v_2(m)}\},\qquad m\in(n,2n]\text{ even},
\]
and all elements of $\mathcal F(m)$ have odd part $o(m)$. Put $S(m)=\sum_{k\in\mathcal F(m)}A(k)$.

\emph{Step 1: fibres with $o(m)\ge3$.} Let $m=2^vo$ with $v\ge1$ and $o\ge3$, and write $a_i=a_i(o)$. By Lemma~\ref{lem:split},
\[
\frac{A(m/2^j)}{A(m)}=\prod_{i=v-j}^{v-1}a_i^{-1}\qquad(1\le j\le v).
\]
By Lemma~\ref{lem:plus}(ii) this is at most $4^{-j}$ for $j<v$ and at most $\tfrac13 4^{-(v-1)}$ for $j=v$. Therefore
\[
\frac{S(m)}{A(m)}\le\sum_{j=1}^{v-1}4^{-j}+\frac13\,4^{-(v-1)}=\frac13,
\qquad\text{i.e.}\qquad A(m)\ge3S(m).
\]

\emph{Step 2: the fibre with $o(m)=1$.} The only power of two in $(n,2n]$ is $2^{A+1}$; its fibre is $\{1,2,\dots,2^A\}$, with sum $\Phi:=\sum_{a=0}^{A}P_a$, and $A(2^{A+1})=P_{A+1}\ge2P_A$.

\emph{Step 3: the fibre of $3\cdot 2^{v}$.} There is exactly one $m_3=3\cdot2^{v_3}$ in $(n,2n]$. Since $3\cdot2^{A-2}<2^A\le n<m_3$, we have $v_3\ge A-1\ge4$. Let $S_3=S(m_3)$ and $T_3=A(m_3)$. By Step~1 and Lemma~\ref{lem:three}, $T_3\ge\max(3S_3,\,2^{v_3}P_{v_3})$, so
\[
T_3\ge\tfrac23\cdot3S_3+\tfrac13\cdot2^{v_3}P_{v_3}\ge 2S_3+\tfrac13\,2^{A-1}P_{A-1},
\]
using that $P_a$ is increasing.

\emph{Step 4: summing.} Let $U$ be the sum of $A(k)$ over $k\le n$ that are not powers of two, so that $f(n)=U+\Phi$ and $U=\sum S(m)$ over even $m\in(n,2n]$ with $o(m)\ge3$. Discarding odd $m$,
\[
\sum_{n<m\le2n}A(m)\ \ge\ 3(U-S_3)+T_3+P_{A+1}\ \ge\ 3U-S_3+\tfrac13\,2^{A-1}P_{A-1}+2P_A
\ \ge\ 2U+2P_A+\tfrac13\,2^{A-1}P_{A-1},
\]
since $S_3\le U$. On the other hand, by \eqref{eq:Pgeom}, $2\Phi=2P_A+2P_{A-1}+2\sum_{a\le A-2}P_a<2P_A+4P_{A-1}$. As $A\ge5$ we have $\tfrac13 2^{A-1}\ge\tfrac{16}3>4$, hence $\sum_{n<m\le2n}A(m)>2U+2\Phi=2f(n)$, and $f(2n)=f(n)+\sum_{n<m\le 2n}A(m)>3f(n)$. \qed

\begin{remark}
The proof gives slightly more: for $n\ge32$ the inequality is strict, and the only fibre that is not tripled ``for free'' by Step~1 is the dyadic fibre $\{1,2,\dots,2^A\}$. The special fibre of $3\cdot2^{v_3}$ is used solely to pay for it.
\end{remark}

\section{The dyadic obstruction}\label{sec:obstruction}

The proof of Theorem~\ref{thm:main} treats every fibre except the dyadic one with a factor $3$ or better, and the dyadic fibre is the reason the constant cannot easily be raised. The following elementary inequality makes this precise.

\begin{proposition}\label{prop:obs}
For $A\ge1$ let $Q_A=\sum A(m)$, the sum over $m\le2^{A+1}$ with $2^A\nmid m$. Then
\[
\frac{f(2^{A+1})}{f(2^A)}\le 1+\tau(F_A)+\frac{Q_A}{P_A}.
\]
\end{proposition}

\begin{proof}
The only $m\le 2^{A+1}$ with $2^A\mid m$ are $2^A$ and $2^{A+1}$, contributing $P_A+P_{A+1}=P_A(1+\tau(F_A))$. Hence $f(2^{A+1})=Q_A+P_A(1+\tau(F_A))$, and $f(2^A)\ge P_A$.
\end{proof}

Two features make the right-hand side hard to control. First, $\tau(F_A)=2$ whenever $F_A$ is prime, and it is not known whether $F_A$ is composite for all large $A$. Second, $P_A=P_{A-1}\tau(F_{A-1})$, while every prime factor of $F_{A-1}$ has multiplicative order exactly $2^{A}$ and therefore divides none of the numbers $2^m-1$ with $2^{A}\nmid m$, i.e.\ none of the terms of $Q_A$. So the size of $Q_A/P_A$ depends on how many divisors $F_{A-1}$ has compared with Mersenne numbers of unrelated index. Lemma~\ref{lem:plus} and its relatives give lower bounds for these quantities but no upper bound for $\tau(F_{A-1})$ better than the trivial one coming from the fact that prime factors of $F_{A-1}$ are $\equiv1\pmod{2^{A}}$. Consequently:

\begin{corollary}\label{cor:obs}
If $\liminf_{n\to\infty}f(2n)/f(n)=\infty$, then $\tau(F_A)+Q_A/P_A\to\infty$ as $A\to\infty$. In particular, if there were infinitely many $A$ with $F_A$ prime and $Q_A=o(P_A)$, then $\liminf f(2n)/f(n)=3$.
\end{corollary}

The second statement follows from Proposition~\ref{prop:obs} and Theorem~\ref{thm:main}. Heuristically $Q_A$ is much larger than $P_A$ (the highly composite indices $m\le 2^{A+1}$ dominate $f$; see Section~\ref{sec:num}), so we expect $\liminf=\infty$; but proving $Q_A/P_A\to\infty$ unconditionally requires an upper bound on the number of prime factors of Fermat numbers that is far beyond current knowledge. In this sense the constant $3$ marks the limit of arguments that, like ours, use only lower bounds of Zsigmondy type. (This last sentence is a heuristic assessment, not a theorem.) The relevance of the powers of two was also pointed out in \cite{EPD}, where it is shown that $\liminf f(2n)/f(n)\ge4$ would follow from $\sum_{2^j\le n}\tau(2^{2^j}-1)=o(f(n))$.

\section{A weak sufficient condition for divergence}\label{sec:conditional}

\begin{hypothesis}\label{hyp:H}
There is $\varepsilon>0$ such that for every $C\ge1$ there is $d_0(C)$ with
\[
\omega(\Phi_d(2))\le d^{(\log2-\varepsilon)/\log\log d}
\]
for all $d\ge d_0(C)$ with $\tau(o(d))\le C$.
\end{hypothesis}

The hypothesis concerns only $d$ of the shape $2^v\cdot o$ with $\tau(o)$ bounded, e.g.\ primes $p$ (Mersenne numbers $2^p-1$), powers of two (Fermat numbers), and $2p$ (the numbers $(2^p+1)/3$). The known bound is $\omega(\Phi_d(2))\ll \varphi(d)/\log d$, and Hypothesis~\ref{hyp:H} asks only for $d^{o(1)}$-type savings of a specific shape. It is implied by \cite[Conjecture~2]{KL}, which asserts $\omega(\Phi_d(2))\le10\log d$ for all $d\ge2$ with finitely many exceptions.

\begin{theorem}\label{thm:cond}
Under Hypothesis~\ref{hyp:H}, $f(2n)/f(n)\to\infty$.
\end{theorem}

\begin{proof}
Since $2^{2k}-1=(2^k-1)(2^k+1)$ with coprime factors,
\begin{equation}\label{eq:start}
f(2n)\ge\sum_{k\le n}A(2k)=\sum_{k\le n}A(k)\,\tau(2^k+1).
\end{equation}
Fix $C\ge1$ and let $B=B_C(n)=\{k\le n:\tau(o(k))\le C\}$. For $k\notin B$, Lemma~\ref{lem:plus}(i) gives $\tau(2^k+1)\ge 2^{\tau(o(k))-1}\ge2^C$, so by \eqref{eq:start}
\[
\frac{f(2n)}{f(n)}\ge 2^C\Bigl(1-\frac{\sum_{k\in B}A(k)}{f(n)}\Bigr).
\]
It suffices to show that $\sum_{k\in B}A(k)=o(f(n))$.

\emph{Upper bound on $B$.} Every prime factor $p$ of $2^k-1$ satisfies $v_p(2^k-1)<k$, so $A(k)\le k^{\omega(2^k-1)}$. Moreover $\omega(2^k-1)\le\sum_{d\mid k}\omega(\Phi_d(2))$. If $k\in B$ and $d\mid k$, then $\tau(o(d))\le\tau(o(k))\le C$, and $\tau(k)\le(\log_2n+1)C$. The function $g(x)=x^{\theta/\log\log x}=\exp(\theta\log x/\log\log x)$ is increasing for $x>e^e$; with $\theta=\log2-\varepsilon$, Hypothesis~\ref{hyp:H} yields a constant $K_C$ such that $\omega(\Phi_d(2))\le K_C+g(n)$ for all $d\le n$ with $\tau(o(d))\le C$. Therefore, for $k\in B$,
\[
\log A(k)\le \log n\cdot(\log_2n+1)\,C\,\bigl(K_C+g(n)\bigr)=n^{(\log2-\varepsilon+o(1))/\log\log n},
\]
and the same bound (with a different $o(1)$) holds for $\log\sum_{k\in B}A(k)\le\log n+\max_{k\in B}\log A(k)$.

\emph{Lower bound on $f$.} Let $k^*\le n$ maximise $\tau(k)$. By Theorem~\ref{thm:zsig}, $\omega(2^{k^*}-1)\ge\tau(k^*)-2$, hence $f(n)\ge A(k^*)\ge2^{\tau(k^*)-2}$. By Wigert's theorem, $\max_{k\le n}\tau(k)=n^{(\log2+o(1))/\log\log n}$, so
\[
\log f(n)\ge n^{(\log2+o(1))/\log\log n}.
\]
Comparing the two bounds, $\sum_{k\in B}A(k)/f(n)\to0$. Hence $\liminf f(2n)/f(n)\ge 2^C$ for every $C$.
\end{proof}

\begin{remark}
The exponent $\log2$ is exactly the one appearing in Wigert's theorem, so Hypothesis~\ref{hyp:H} is the natural threshold for this argument: the mass of $f(n)$ carried by indices with few odd divisors must be beaten by the contribution $2^{\tau(k^*)}$ of a single highly composite index. The proof does not need any bound on $\omega(\Phi_d(2))$ for $d$ with many odd divisors.
\end{remark}

\section{Numerical data}\label{sec:num}

We factored $\Phi_d(2)$ for all $d\le200$ with PARI/GP and assembled $A(k)=\tau(2^k-1)$ for $k\le200$, checking in each case that the product of the factors equals $2^k-1$. (Primality of the factors is certified by PARI's BPSW test; no counterexample to BPSW is known.) This gives $f(n)$ for $n\le200$ and the ratio $f(2n)/f(n)$ for $n\le100$. Theorem~\ref{thm:main} holds throughout this range, with equality only at $n=1,2,4$; the smallest ratio with $n\ge32$ is $f(80)/f(40)\approx14.26$. Some values:
\[
\begin{array}{r|rrr}
n & f(n) & f(2n) & f(2n)/f(n)\\\hline
1&1&3&3\\
2&3&9&3\\
3&5&17&3.4\\
4&9&27&3\\
8&27&101&3.74\\
16&101&539&5.34\\
32&539&8157&15.13\\
40&1311&18689&14.26\\
64&8157&150467&18.45\\
96&40023&7338375&183.35\\
100&48507&7930647&163.49
\end{array}
\]
The values are dominated by highly composite indices: for example $A(120)=73728$ while $A(128)=512$, and the term $k=120$ alone accounts for about half of $f(120)=143465$. Our values agree with those reported in \cite{EPD} where they overlap.

\subsection*{Acknowledgement}
The arguments in this note were developed with the assistance of AI tools and checked by the author.


\begin{thebibliography}{9}

\bibitem{EP}
T.~F.~Bloom, Erd\H{o}s Problem \#893, \url{https://www.erdosproblems.com/893}.

\bibitem{EPD}
P.~White, Erd\H{o}s Problem \#893: Divisors of $2^k-1$ growth --- working report, \emph{Erd\H{o}s Problem a Day} (2026), \url{https://erdosproblemaday.com/report/893}.

\bibitem{KL}
V.~Kova\v{c} and F.~Luca, On the number of divisors of Mersenne numbers, \emph{Experimental Mathematics} (2026), \url{https://doi.org/10.1080/10586458.2026.2636060}; arXiv:2506.04883.

\end{thebibliography}
\end{document}